\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=30mm]{geometry}
\usepackage{amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Negative prime discriminants of cubic fields and all odd orders of dyadic ideal classes},
  pdfauthor={Shiwei Chen},
  pdfsubject={Imaginary quadratic class groups and cubic fields}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{calculation}[theorem]{Calculation}
\numberwithin{equation}{section}
\DeclareMathOperator{\Cl}{Cl}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\wt}{wt}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F_2}
\newcommand{\Primes}{\mathcal P}
\newcommand{\First}{\mathcal F}
\newcommand{\Exc}{\mathcal E}
\newcommand{\Sel}{\mathcal V}
\newcommand{\R}{\mathcal R}
\newcommand{\ev}{\mathsf E}
\newcommand{\od}{\mathsf O}
\newcommand{\atom}[1]{\left[#1\right]}
\newcommand{\one}{\mathbf 1}
\newcommand{\step}[1]{\smallskip\noindent\emph{#1.}\enspace}
\title[Prime discriminants and dyadic ideal classes]{Negative prime discriminants of cubic fields\\
  and all odd orders of dyadic ideal classes}
\author{Shiwei Chen}
\address{Nanjing Tech University, Nanjing 211816, China}
\email{zabc@njtech.edu.cn}

\urladdr{\href{https://orcid.org/0009-0001-2523-700X}{0009-0001-2523-700X}}
\date{December 30, 2026}

\begin{document}
\begin{abstract}
Two counts of a ternary quadratic form give $\gg\log X$ distinct cubic
field discriminants $-p$ with $p\le X$ prime and $p\equiv7\pmod{24}$.
For these congruence conditions we study the order of a prime above
$2$ in the class group of $\Q(\sqrt{-p})$. A marked theta series
gives every odd nonsquarefree order. With a finite calculation we
obtain every positive odd order $m$ with $p<2^{m+2}$ and improve
the cubic lower bound to $(1/3+1/\pi^2-o(1))\log_2 X$.
\end{abstract}
\maketitle

\section{A short proof for cubic fields}\label{sec:short}

Let $\Primes$ be the primes $p\equiv7\pmod{24}$ and put
$K_p=\Q(\sqrt{-p})$. Its discriminant is $-p\equiv1\pmod8$, so $2$
splits. The two primes above $2$ have inverse classes in $\Cl(K_p)$.
Write $d_p$ for their common order.

\begin{theorem}\label{thm:short}
For each fixed positive odd squarefree $b$, there are $\gg_b\log X$
primes $p\in\Primes$ up to $X$ with $b\mid d_p$ and $d_p$ squarefree.
In particular, $\gg\log X$ distinct integers $-p$ with $p\in\Primes$,
$p\le X$, are discriminants of cubic fields.
\end{theorem}

\begin{proof}
For odd $m\ge1$ call a solution of the norm equation
\begin{equation}\label{eq:norm}
          x^2+p y^2=2^{m+2},\qquad x,y>0\text{ odd},\quad p\in\Primes,
\end{equation}
\emph{selected} if $v_p(y)$ is even. We compute the parity of the number $N_m$
of selected solutions by counting positive odd triples satisfying
\begin{equation}\label{eq:ternary}
                    x^2+4w^2+3v^2=2^{m+2}.
\end{equation}

\step{Fixing $x$}
For odd $n>0$ let $I(n)$ count ideals of norm $n$ in the norm-Euclidean
ring $E=\Z[(1+\sqrt{-3})/2]$. Each ideal has six generators.
The units map two-to-one onto $(E/2E)^\times$ of order three.
Two generators reduce to $1$, hence have integral coordinates in
$1,\sqrt{-3}$. The other four have two odd numerators over $2$.

Take $n=2^{m+2}-x^2>0$. Then $n\equiv7\pmod8$ and $3\nmid n$
since $2^{m+2}\equiv2\pmod3$. In $n=u^2+3v^2$ reduction modulo $8$
forces $u$ twice an odd integer and $v$ odd. Dividing the $2I(n)$
integral generators by four for signs gives $I(n)/2$ positive pairs
$(w,v)$ in~\eqref{eq:ternary}. An inert prime to odd exponent makes
$I(n)=0$. Otherwise ideal factorization gives
$I(n)=\prod_{\ell\ {\rm split}}(v_\ell(n)+1)$.
As $n$ is nonsquare, the half-count is odd precisely when one split
prime $p$ has exponent $1\bmod4$ and all other exponents are even.
Equivalently $n=py^2$ with $v_p(y)$ even and $p$ split in $E$.
Now $p\equiv1\pmod3$ and $p\equiv7\pmod8$, exactly $p\in\Primes$.
The factorization determines $p,y$ uniquely. Thus for each $x$ the
parity is the indicator of a selected solution.

\step{Fixing $w$}
Now $B=2^m-w^2>0$ is odd and prime to $3$. The four odd-numerator
generators per ideal give $I(B)$ positive odd solutions of
$x^2+3v^2=4B$ after division by four for signs. This is odd precisely
for a square $B$. For $m\ge3$, $B\equiv7\pmod8$ excludes squares.
For $m=1$ only $w=1$ occurs and $B=1$. Hence
\begin{equation}\label{eq:parity}
                         N_m\equiv\one_{m=1}\pmod2 .
\end{equation}

\step{Passing to multiples}
Fix $p$ and temporarily allow every $m\ge1$.
Before selection, \eqref{eq:norm} has a solution precisely when
$d_p\mid m$, and then just one, denoted $(x_{p,m},y_{p,m})$.
Indeed $\alpha=(x+y\sqrt{-p})/2$ has norm $2^m$ and lies outside
$2\mathcal O_{K_p}$, so its ideal is a pure power of one dyadic prime.
Conversely a generator of a principal pure power has odd numerators.
Even numerators would give integral coordinates of the same parity by
evenness of the norm, putting the generator in $2\mathcal O_{K_p}$.
Conjugation and the units $\pm1$ give exactly one positive pair.

At $mu$ the generator is $\alpha^u$ up to sign and conjugation. For odd $u\ge1$,
\begin{equation}\label{eq:jump}
                     v_p(y_{p,mu})=v_p(y_{p,m})+v_p(u).
\end{equation}
It suffices to raise to an odd prime $\ell$. The ratio of the new
imaginary numerator to $y$ is, up to sign,
\[
  2^{1-\ell}\sum_{i=0}^{(\ell-1)/2}
    \binom{\ell}{2i+1}x^{\ell-1-2i}y^{2i}(-p)^i .
\]
Since $p\nmid x$ by~\eqref{eq:norm}, the initial term has valuation
$v_p(\ell)$. Later terms contain $p$. If $\ell=p$, each interior term
also has a binomial factor divisible by $p$, and the last contains
$p^{(p-1)/2}$ with $(p-1)/2\ge3$. This proves~\eqref{eq:jump}.

\step{First occurrences}
Let $\First_m$ be the set of selected primes with $d_p=m$.
For odd squarefree $m$, sum~\eqref{eq:parity} over its divisors.
Before selection each eligible $p$ occurs at $d_p e$ for $e\mid m/d_p$.
Toggling any prime factor of $m/d_p$ different from $p$ pairs equal
indicators by~\eqref{eq:jump}. If $m/d_p=p$, exactly one indicator is one.
Thus
\begin{equation}\label{eq:shortinv}
       |\First_m|+\#\{p\in\Primes:p d_p=m\}\equiv1\pmod2 .
\end{equation}
By~\eqref{eq:norm}, $p<2^{d_p+2}$. Among $p d_p\le Y$,
those with $p>\sqrt Y$ have $d_p>\tfrac12\log_2 Y-2$, so all such
$p$ are $\ll Y/\log Y$. Chebyshev's bound gives $O(Y/\log^2Y)$
exceptional indices. The number of odd squarefree multiples of $b$
up to $Y$ is asymptotic to
\begin{equation}\label{eq:sieve}
 \frac Yb\prod_{\ell\mid 2b}(1-\ell^{-1})
           \prod_{\ell\nmid 2b}(1-\ell^{-2}).
\end{equation}
Here and below $\ell$ runs over primes in Euler products.
Indeed, $m/b$ must be squarefree and coprime to $2b$. The Chinese
remainder theorem gives the factors at each finite cutoff $z\ge2b$.
Larger prime squares cost at most $(Y/b)\sum_{\ell>z}\ell^{-2}$
indices, and the product in~\eqref{eq:sieve} is positive.
Take $Y=\lfloor\log_2 X\rfloor-2$. Each nonexceptional index supplies
a prime up to $X$, distinct across indices since $d_p=m$.

\step{Cubic fields}
Take $b=3$. Since $3\mid d_p$, the finite abelian group $\Cl(K_p)$
has a cyclic quotient of order three. The Hilbert class field theorem
gives a cyclic unramified cubic extension of $K_p$. Conjugation inverts
classes since $I\bar I$ is principal. By equivariance of the Artin map
the kernel is stable and the extension is Galois over $\Q$, with group
$C_3\rtimes C_2\simeq S_3$. Only $p$ ramifies at finite places, with
inertia of order two. In the action on three letters tame inertia
is generated by a transposition. The discriminant exponent of a cubic
subfield is three minus the number of inertia orbits, hence one.
Complex conjugation also acts by a transposition, giving signature
$(1,1)$ and discriminant $-p$. This is the needed direction of
Hasse's correspondence~\cite{hasse}.
\end{proof}

For arbitrary positive odd $b$ we will retain the divisibility
conclusion of Theorem~\ref{thm:short} for $\gg_b\log X$ primes. The squarefreeness condition on $d_p$ must
then be dropped whenever $b$ is nonsquarefree. The next step is to
distinguish an empty set $\First_m$ from one of positive even size.
\newpage

\section{The order problem}\label{sec:statements}

\subsection{A correction at the ramified prime}
A solution at $m$ also occurs at every multiple of $m$, with its
coordinates changed by powering. Equation~\eqref{eq:jump} explains
why one prime can survive the cancellation of earlier occurrences.
For odd $m\ge1$ write
\[
 \begin{aligned}
 \Sel_m&=\{p\in\Primes:d_p\mid m,\ v_p(y_{p,m})\text{ even}\},\\
 \First_m&=\{p\in\Sel_m:d_p=m\},\\
 \Exc_m&=\{p\in\Primes:m=d_p p^a\text{ for some }a\ge1\}.
 \end{aligned}
\]
Thus $N_m=|\Sel_m|$. The correction set $\Exc_m$ is disjoint
from $\First_m$, and its definition uses no selection at $m$.
For example $\Sel_1=\{7\}$ and $\Sel_3=\{7,31\}$, with $x_{7,3}=5$
and $x_{31,3}=1$. At $m=7$ the old solution $(13,7)$ for $p=7$
fails selection. Checking the odd $x$ with $x^2<512$ gives
\[
  \First_7=\{151,223,463,487\},\qquad \Exc_7=\{7\}.
\]
Parity in~\eqref{eq:shortinv} allows this set of four first primes
but would also allow none.

Let $\rad(m)$ be the product of the distinct prime divisors of $m$,
with $\rad(1)=1$. Write $s_2(j)$ for the number of ones in the binary
expansion of $j$ and put
\[
      r(x)=\frac{x^2-1}{8}\quad(x\text{ odd}),\qquad
      k_m=\frac{m/\rad(m)-1}{2}.
\]
For $P\in\F[X]$ let $\nu(P)=\ord_{X=1}P$, with $\nu(0)=+\infty$.

\begin{theorem}[First occurrences]\label{thm:moment}
For every odd $m\ge1$ one has $|\Exc_m|\le1$ and
\begin{equation}\label{eq:main}
  W_m(X)=\sum_{p\in\First_m\cup\Exc_m} X^{r(x_{p,m})}
  \quad\text{satisfies}\quad \nu(W_m)=k_m .
\end{equation}
In particular,
\begin{equation}\label{eq:weight}
 \begin{aligned}
 |\First_m|+|\Exc_m|&\ge 2^{s_2(k_m)},\\
 |\First_m|+|\Exc_m|&\equiv\one_{m\ {\rm squarefree}}\pmod2 .
 \end{aligned}
\end{equation}
Thus $\First_m$ is nonempty for every odd nonsquarefree $m$ and
every odd squarefree $m$ outside $\{p d_p:p\in\Primes\}$.
\end{theorem}

The proof in Sections~\ref{sec:binary}--\ref{sec:invert} uses only
formal identities and arithmetic. Section~\ref{sec:mark} marks the first coordinate
of~\eqref{eq:ternary} and determines the first nonzero binomial moment
before inverting. To treat the remaining squarefree indices we retain
more coefficients in a coordinate invariant under powering.

\begin{theorem}[All odd orders]\label{thm:all}
For every positive odd $m$ there is a prime $p\in\Primes$ with
$d_p=m$ and $v_p(y_{p,m})$ even. Every such $p$ satisfies $p<2^{m+2}$.
For squarefree odd $m>3$ one has
\[
             |\First_m|+|\Exc_m|\ge3,\qquad |\First_m|\ge2 .
\]
\end{theorem}

Sections~\ref{sec:coordinate}--\ref{sec:high} prove
Theorem~\ref{thm:all}. Three finite calculations suffice. We compare
two complete states of a recurrence, test $2^{14}$ subsets and solve
two systems with the same nine-by-nine binary matrix. A difference
identity makes this matrix valid for arbitrarily large indices.

\subsection{What is counted}
For positive odd $b$ and a finite set $S$ of odd primes put
\[
 P_{b,S}(X)=\#\{p\in\Primes:p\le X,\ b\mid d_p,\
                  v_\ell(d_p)=v_\ell(b)\ \text{for all }\ell\in S\}.
\]
Write $\mathcal C(X)$ for the number of distinct discriminants $-p$ of cubic
fields with $p\in\Primes$ and $p\le X$. Corollaries~\ref{cor:elementary} and~\ref{cor:dihedral}
give logarithmic lower bounds for these counts.
With Theorem~\ref{thm:all} the bounds become
\begin{equation}\label{eq:counts}
 \begin{aligned}
 P_{b,S}(X)&\ge
   \frac{\log_2 X}{b}\prod_{\ell\in S}(1-\ell^{-1})
   -O_{b,S}\!\left(\frac{\log X}{(\log\log X)^2}\right),\\
 \mathcal C(X)&\ge\left(\frac13+\frac1{\pi^2}-o(1)\right)\log_2 X .
 \end{aligned}
\end{equation}
See Corollary~\ref{cor:counts} in Section~\ref{sec:counts}.
In $P_{b,S}(X)$ the order varies. Fixing $d_p=b$ gives only finitely
many primes, since each satisfies $p<2^{b+2}$. The valuation equalities
refer to the order of the dyadic class. For odd prime valuations of the class number $h(K_p)$ we obtain
lower bounds from $d_p\mid h(K_p)$.
The estimates give no positive density among primes.

\subsection{Relation to previous results}
Lemke Oliver and Thorne~\cite[p.~2]{lot} discuss the question of
prime discriminants in degrees three, four and five.
Taniguchi and Thorne~\cite[Theorem~1]{tt} obtain $\gg X/\log X$
cubic fields with squarefree discriminant having at most three prime
factors. The count $\mathcal C(X)$ requires a single prime and counts each
discriminant once. For a fixed quadratic field of discriminant $D$,
the classical cubic count is $(|\Cl(D)[3]|-1)/2$, where $\Cl(D)$ denotes
its ideal class group. See Bhargava, Shankar and
Tsimerman~\cite[\S8.5]{bst} for this correspondence and
\cite[Theorems~1 and~2]{bst} for the Davenport--Heilbronn
theorems~\cite{dh} on counting cubic fields and averaging quadratic
$3$-torsion.

There is a related distinction for elliptic curves. Huang, Li,
L\"u, Wang and Wang~\cite[proof of Corollary~1.3]{hllww} give
\[
     y^2+y=x^3+b^2x+(a-1)/4,\qquad p=27a^2+64b^6
\]
with $a\equiv1\pmod4$ and $p$ prime. The curve has discriminant
$-p$. To obtain the cubic field from a nonzero point of order two,
put $y=-1/2$ and $z=2x$. Then $z^3+4b^2z+2a=0$. The polynomial
is Eisenstein at $2$ and has discriminant $-4p$. Total ramification
at $2$ is tame, giving field exponent two, and an index square cannot
remove the single factor $p$. Thus the cubic field has discriminant
$-4p$. Here $p\equiv3\pmod8$.

For imaginary quadratic fields, Nagell~\cite[S\"atze V--VI]{nagell}
proved infinitude with a prescribed class-number divisor. Ankeny
and Chowla~\cite[Theorem~1 and \S3]{ac} used squarefree values
of $3^g-x^2$ and a prime above $3$. Yamamoto~\cite[Part~I,
Theorems~1--2]{yam} obtained prescribed local behavior and subgroups
$C_n\times C_n$. His Corollary~2 prescribes divisibility of the
\emph{index} of the subgroup generated by a split prime.
Kisilevsky, Neftin and Sonn~\cite[Proposition~5.1 and p.~1089]{kns}
discuss the prime-discriminant question in connection with minimal
ramification.

Hoque~\cite[Theorem~1.1 and its proof]{hoque} already realizes
exact dyadic orders without imposing primality of the absolute
discriminant. In his notation take $a=1$, the norm prime $2$ and
$n=m\ge3$ odd. The extra hypotheses for $a\ne1$ and all four
exceptional triples disappear. The proof identifies the class of
a prime above $2$ and shows that its order is $m$ in
$\Q(\sqrt{1-2^{m+2}})$. The squarefree part can be composite,
as $2^{11}-1=23\cdot89$ illustrates for $m=9$.
Theorem~\ref{thm:all} imposes the prime discriminant $-p$ with
$p\in\Primes$ while allowing the first coordinate in~\eqref{eq:norm}
to vary.

\section{Transport and binary moments}\label{sec:binary}

\subsection{The dyadic class}
We need a bound on $d_p$ to identify the correction prime.
We also record the effect of powering on the first coordinate.
For indeterminates $x,N$ define
\[
        L_0=2,\qquad L_1=x,\qquad L_j=xL_{j-1}-NL_{j-2}\quad(j\ge2).
\]

\begin{lemma}\label{lem:order}
For $p\in\Primes$ the order $d_p$ is odd and $d_p<p$.
For every $m\ge1$ divisible by $d_p$ and odd $u\ge1$,
\begin{equation}\label{eq:trace}
                 x_{p,mu}=|L_u(x_{p,m},2^m)|.
\end{equation}
\end{lemma}
\begin{proof}
Suppose $[I]^2=1$. Since conjugation inverts classes we can write
$I=(\gamma)\bar I$, where $\gamma\bar\gamma=1$ by norms.
Take $\beta=1+\gamma$ for $\gamma\ne-1$ and $\beta=\sqrt{-p}$
otherwise. Then $\gamma=\beta/\bar\beta$, so $I/(\beta)$ is invariant
under conjugation. Its split factors come in equal pairs, inert prime
ideals are rational and the only ramified prime is $(\sqrt{-p})$.
Thus $I$ is principal. This proves that $\Cl(K_p)$ has odd order.

An integral ideal $I$ in the complex plane has covolume
$\sqrt p\,\mathrm N(I)/2$. A shortest nonzero vector $\beta$ is
primitive, so it extends to a lattice basis. Reduce the second vector
along $\beta$ until its projection has length at most $|\beta|/2$.
Its perpendicular component then has length at least
$\sqrt3\,|\beta|/2$. Comparing areas gives
$|\beta|^2\le\sqrt{p/3}\,\mathrm N(I)$. The integral ideal
$(\beta)I^{-1}$ represents the inverse class. Since prime factorization
gives at most $\tau(k)\le k$ ideals of norm $k$, putting
$n=\lfloor\sqrt{p/3}\rfloor$ gives
\[
               d_p\le h(K_p)\le\sum_{k=1}^n k\le n^2<p .
\]
Finally the generator in Section~\ref{sec:short} and its conjugate
are the roots of $Z^2-x_{p,m}Z+2^m$. The sum of their $u$th powers
is $L_u(x_{p,m},2^m)$, which proves~\eqref{eq:trace}.
\end{proof}

\subsection{Two triangular changes}
Let $T_n=n(n+1)/2$, so $r(2n+1)=T_n$. For $z\in\Z_2$ with
binary digits $z_i$ define
\begin{equation}\label{eq:bits}
     \atom z=(1+T)^z:=\prod_{i:z_i=1}(1+T^{2^i}),\qquad
     b_j(z)=[T^j]\atom z=\prod_{i:j_i=1}z_i
\end{equation}
in $\F[[T]]$. Here $j_i$ denotes digit $i$ of $j$.
For nonnegative integers $z$, Frobenius gives
$b_j(z)=\binom zj\bmod2$. In particular $\nu(\sum X^z)$ is
the first $j$ with $\sum b_j(z)=1$, where both sums run over
the same finite multiset. We call the latter sum the $j$th moment.

\begin{lemma}\label{lem:binary}
Each of the following replacements of $b_j(z)$ is a sum of $b_j(z)$
and a fixed linear combination of the $b_i(z)$ with $i<j$ over $\F$.
\begin{enumerate}
\item On $z=T_n$, use $\binom{n+j}{2j}\bmod2$.
\item Use $b_j(f(z))$ for an isometry $f$ of $\Z_2$. In particular,
on $z=r(x)$ one may replace $x$ by $|L_u(x,2^d)|$ for fixed
$d\ge1$ and odd $u\ge1$.
\end{enumerate}
Consequently each change preserves the first nonzero moment.
\end{lemma}

\begin{proof}
The polynomial
\[
          P_j(z)=\frac{2^j}{(2j)!}\prod_{i=0}^{j-1}(z-T_i)
\]
has value $\binom{n+j}{2j}$ at $T_n$, since
$2(T_n-T_i)=(n-i)(n+i+1)$. Triangular numbers are dense in $\Z_2$.
Indeed $1+8z$ has an odd square root to every finite precision.
Starting modulo $8$, adding $2^{k-1}$ to an odd root modulo $2^k$
flips bit $k$ of its square for $k\ge3$. Positive odd representatives
$2n+1$ then give the required approximations to $z$ by $T_n$.
By continuity $P_j$ takes values in $\Z_2$ throughout $\Z_2$.
Its coefficients in the Newton basis $\binom zi$ are forward
differences at zero, hence $2$-integral. The coefficient at $i=j$
is $2^j j!/(2j)!$, the reciprocal of an odd integer. We also use
$P_j$ for its reduction modulo two.

An isometry preserves agreement of all lower digits and flips the
output bit $i$ when just the input bit $i$ is flipped modulo $2^{i+1}$.
Thus output digit $i$ is $z_i$ plus a function of the lower digits.
Any such function has a multilinear polynomial representation over
$\F$. In~\eqref{eq:bits} the leading monomial survives, and in every
other monomial the highest replaced bit is missing. Reducing repeated
digits by $z_i^2=z_i$ leaves only smaller binary indices.

For the particular change in the lemma, $L_u(x,2^d)$ has only odd
powers of $x$ and reduces to $x^u$ modulo two. Write
$L_u(x,2^d)^2=F(x^2)$. Then $F(1)\equiv1\pmod8$ and $F'(1)$ is odd.
Consequently
\[
       f(z)=\frac{F(1+8z)-1}{8}=c+az+8G(z),
       \qquad c,a\in\Z,\quad a\text{ odd},\quad G\in\Z[z].
\]
Differences are multiplied by odd units. This gives an isometry,
bijective on each finite residue set and hence on $\Z_2$.
\end{proof}

\section{Marking the ternary count}\label{sec:mark}

For odd $m$ define the polynomial
\[
                  V_m(X)=\sum_{p\in\Sel_m}X^{r(x_{p,m})}.
\]
Its value at $1$ gives only the parity in~\eqref{eq:parity}.
The order of vanishing records the first moment that survives.

\begin{proposition}\label{prop:moment}
For every $s\ge0$ one has $\nu(V_{2s+1})=s$.
\end{proposition}

\subsection{Two product identities}
All series in this section are formal, with coefficients in $\F$.
Use the series
\[
 A(q)=\sum_{n\ge0}q^{T_n},\qquad
 \delta(q)=\sum_{\substack{x>0\\ x\ {\rm odd}}}q^{x^2}=q A(q)^8,
 \qquad D(q)=\delta(q)+\delta(q^3).
\]
To mark $x=2n+1$ by the polynomials $P_j(T_n)$, put
\[
 B(t,q)=\prod_{n\ge1}\left(1+\frac{tq^n}{(1+q^n)^2}\right),
 \qquad C(t,q)=\frac{B(t,q)}{B(t,q^2)} .
\]
The latter product runs over odd $n$. These are the products for
MacMahon's generalized divisor sums reduced modulo two.
For their Chebyshev and Jacobi expansions see Andrews and
Rose~\cite[Theorem~1 and Corollary~2]{ar}. The elementary symmetric
functions in $q^n/(1-q^n)^2$ are described by Amdeberhan, Andrews
and Tauraso~\cite[\S6]{aat}. We shall use the identities
\begin{align}
 A(q)B(t,q)&=\sum_{n,j\ge0}\binom{n+j}{2j}t^j q^{T_n},
        \label{eq:mark}\\
 C(t,q)&=C(t^2,q^4)+t\delta(q)B(t^2,q^8).
        \label{eq:dissect}
\end{align}

Substitute $t=z+z^{-1}$. This is injective on each polynomial
coefficient of $q$ by the highest Laurent power. Jacobi's triple
product gives
\[
 \sum_{n\in\Z}z^n q^{n(n+1)/2}
  =(1+z^{-1})\prod_{n\ge1}(1+q^n)(1+zq^n)(1+z^{-1}q^n).
\]
Pairing $n$ with $-n-1$ permits cancellation of $1+z^{-1}$ in
the Laurent polynomial ring. The coefficient at $T_n$, $n\ge0$,
is then $J_n(t)=\sum_{i=-n}^n z^i$. After cancellation, setting
$z=1$ gives $A(q)=\prod_{n\ge1}(1+q^n)^3$. In general
\[
       J_0=1,\qquad J_1=1+t,\qquad
       J_n=tJ_{n-1}+J_{n-2}\quad(n\ge2).
\]
Applying Pascal's identity twice shows that
$\sum_{j\ge0}\binom{n+j}{2j}t^j$ satisfies the same recurrence
and initial conditions modulo two. Since
$(1+zq^n)(1+z^{-1}q^n)=(1+q^n)^2+tq^n$, this proves~\eqref{eq:mark}.

Apply the triple product to $\sum_{x\in\Z}z^x q^{x^2}$ and divide
the product by its specialization at $z=1$, which equals one in
characteristic two. This yields
\[
                  C(t,q)=1+\sum_{x\ge1}(z^x+z^{-x})q^{x^2}.
\]
The even part, including the constant, is $C(t^2,q^4)$. For
$x=2n+1$ the Laurent coefficient is $tJ_n(t^2)$ by cancellation.
The odd terms now give~\eqref{eq:dissect} by $x^2=1+8T_n$
and~\eqref{eq:mark}.

\subsection{Three unmarked series}
Define $H=qA(q)^5 A(q^3)$, and suppress the argument $q$ when
there is no ambiguity. We claim
\begin{equation}\label{eq:HD}
        D=qA(q^2)A(q^6),\qquad H^2=\delta D,\qquad H=\delta+D^2 .
\end{equation}
Indeed $[q^b]qA(q^2)A(q^6)$ counts positive odd solutions of
$x^2+3v^2=4b$ modulo two, since the exponent is $1+2T_n+6T_c$.
There is no even exponent. At odd $b$ this is $I(b)$ modulo two
by the second count in Section~\ref{sec:short}. Now $3$ may divide
$b$. Since $3$ ramifies it gives one ideal at each exponent,
so $I(b)$ is odd precisely for an odd square or three times one.
This proves the first identity. Frobenius gives $H^2=\delta D$
and $D^4=\delta(q)\delta(q^3)$. Thus $(\delta+D^2)^2=\delta D$,
and squaring is injective.

Let $Uf=\sum_{n\ge0}([q^{2n}]f)q^n$, keeping $t$ fixed. Then
\begin{equation}\label{eq:table}
 \begin{array}{c|ccc}
 f&H&D&\delta\\ \hline
 Uf&D&0&0\\
 U(\delta f)&\delta&H&\delta
 \end{array}
\end{equation}
by~\eqref{eq:HD}, since $U$ kills odd support and
$U(g(q)^2)=g(q)$ for unmarked $g$. In particular
$\delta H=\delta^2+\delta D^2$ with the second summand supported
on odd powers of $q$.

\subsection{A ring stable under extraction}
Set $B_{b,a}=B(t^{2^b},q^{2^a})$ for $a,b\ge0$. Let $\R$ be the
closed $\F$-subalgebra of $\F[[t,q]]$ generated by $t$ and
all $B_{b,a}^{\pm1}$ in the $(t,q)$-adic topology.
The point of working in $\R$ is to control division by the odd part
of the series. In particular, divisibility by $t$ below always means
divisibility \emph{in this ring}.

\begin{lemma}\label{lem:split}
Put $Z=t\delta(q)$. Then $Z\in\R$, and every $W\in\R$ has a unique
decomposition
\begin{equation}\label{eq:split}
             W=(\ev W)(t,q^2)+Z(\od W)(t,q^2),
             \qquad \ev W,\od W\in\R .
\end{equation}
The operators $\ev,\od$ are $\F[[t]]$-linear. For every $b\ge1$,
$a\ge0$,
\begin{equation}\label{eq:units}
 B_{b,a}^{\pm1},\ C(t^{2^b},q^{2^a})^{\pm1}
             \in 1+t^{2^b-1}\R .
\end{equation}
If $W\equiv B\pmod{t\R}$, then $\ev W\equiv\od W\equiv B\pmod{t\R}$.
\end{lemma}

\begin{proof}
The ring is stable under $q\mapsto q^2$ and contains the indicated
substitutions of $C$. Solving~\eqref{eq:dissect} for $Z$ by multiplication
by $B_{1,3}^{-1}$ puts $Z$ in $\R$. Denote the image under
$q\mapsto q^2$ by $\R_2$. Since $Z^2=tZ(t,q^2)$,
$\R_2+Z\R_2$ is a subring. It is closed since the ambient ring is
an inverse limit of finite rings, $\R$ is compact, and the sum is
a continuous image of $\R\times\R$. The two summands have disjoint
parities of $q$-support, and multiplication by $Z$ is injective.

Generators with $a>0$ belong to $\R_2$. For the others use
\begin{equation}\label{eq:active}
 B_{b,0}=B_{b,1}\left(
      \frac{B_{b+1,2}}{B_{b+1,3}}
       +t^{2^b-1}Z B_{b+1,3}\right),
\end{equation}
which follows from~\eqref{eq:dissect}. Each reciprocal also lies
in the sum, since $B_{b,0}^{-1}=B_{b,0}B_{b+1,1}^{-1}$ by Frobenius.
This proves~\eqref{eq:split}. Uniqueness gives linearity.

Iterate~\eqref{eq:dissect} to obtain
\[
 C(t^{2^b},q)-1
 =\sum_{i\ge0} t^{2^{b+i}}\delta(q^{4^i})
                    B(t^{2^{b+i+1}},q^{8\cdot4^i}) .
\]
The residual product tends to one. Each summand contains
$Z(t,q^{4^i})\in\R$ and at least $2^b-1$ further powers of $t$.
The ideal $t^{2^b-1}\R$ is closed by compactness.
Substitute $q^{2^a}$ for $q$ and use
$B_{b,a}=\prod_{i\ge0}C(t^{2^b},q^{2^{a+i}})$ to obtain
\eqref{eq:units}, including the assertion for reciprocals since all
these elements are units in $\R$.

Finally~\eqref{eq:active} at $b=0$ gives
\[
       \ev B=B C(t^2,q^2),\qquad \od B=B B(t^2,q^4).
\]
Apply~\eqref{eq:units} and linearity to $W-B\in t\R$.
\end{proof}

\subsection{The first nonzero coefficient}
\begin{proof}[Proof of Proposition~\ref{prop:moment}]
Using $U(f(q)g(t,q^2))=(Uf)(q)g(t,q)$ in~\eqref{eq:table} gives
\begin{equation}\label{eq:trans}
 \begin{aligned}
 U(HW)&=D\,\ev W+t\delta\,\od W,\\
 U(DW)&=tH\,\od W,\\
 U(\delta W)&=t\delta\,\od W .
 \end{aligned}
\end{equation}
In $2s$ steps starting at $HB$, the only path avoiding $\delta$
is $(H\to D\to H)^s$. It contributes a factor $t^s$. Entry into
$\delta$ after $i<s$ such pairs costs $i+(2s-2i)=2s-i>s$
powers of $t$ in all. By Lemma~\ref{lem:split} the remaining factor
on the first path is $B$ modulo $t\R$, so equals one at $t=0$.
Since $[q]H=1$, including when $s=0$ we have
\begin{equation}\label{eq:firstbit}
       [q^{2^{2s}}]HB=[q]U^{2s}(HB)\equiv t^s\pmod{t^{s+1}} .
\end{equation}

Now $HB=q(AB)A(q^4)A(q^3)$. For $x=2n+1$, $w=2i+1$, $v=2c+1$
the exponent of $q$ is
\[
             1+T_n+4T_i+3T_c=\frac{x^2+4w^2+3v^2}{8}.
\]
At $m=2s+1$ the exponent in~\eqref{eq:firstbit} is $2^{m-1}$.
By~\eqref{eq:mark} the mark depends only on $x$, so the parity
calculation at fixed $x$ in Section~\ref{sec:short} gives exactly
\begin{equation}\label{eq:marked}
 [q^{2^{2s}}]HB
    =\sum_{p\in\Sel_m}\sum_{j\ge0}P_j(r(x_{p,m}))t^j .
\end{equation}
By Lemma~\ref{lem:binary} the first nonzero coefficient has the same
index as in $V_m(1+t)$. This proves the proposition.
\end{proof}

\section{Inversion and arithmetic consequences}\label{sec:invert}

\subsection{Selection before transport}
For each squarefree divisor $u$ of $m$, select primes at $d=m/u$,
then transport their solutions to $m$ without applying the selection
a second time. The resulting polynomial is
\[
          Z_{m,u}(X)=\sum_{p\in\Sel_{m/u}}X^{r(x_{p,m})}.
\]
By~\eqref{eq:trace}, every term undergoes the same change of coordinate
for fixed $m,u$. Lemma~\ref{lem:binary} and Proposition~\ref{prop:moment}
therefore give
\[
             \nu(Z_{m,u})=\frac{m/u-1}{2}.
\]
The orders of vanishing are distinct and the smallest is $k_m$,
attained at $u=\rad(m)$. Thus the sum has the order of vanishing claimed in~\eqref{eq:main}.

\begin{proof}[Proof of Theorem~\ref{thm:moment}]
We identify that sum. For a fixed $p$ with $m=d_p v$ the possible
$u$ before selection are exactly $u\mid\rad(v)$, even if $v$ and
$d_p$ share factors. Each contribution has the same monomial at $m$.
By~\eqref{eq:jump}, selection for a given $u$ is equivalent to
\[
                 v_p(y_{p,d_p})+v_p(v)-\one_{p\mid u}\equiv0\pmod2 .
\]
Any prime divisor of $v$ different from $p$ pairs equal
coefficients by toggling its presence in $u$. For $v=1$ this is
the defining test for $\First_m$. For every $v=p^a$, $a\ge1$,
the two choices $u=1,p$ give complementary coefficients.
Thus
\begin{equation}\label{eq:inversion}
             \sum_{u\mid\rad(m)}Z_{m,u}=W_m .
\end{equation}
A correction prime $p$ is the largest prime factor of $m$ since
$d_p<p$ by Lemma~\ref{lem:order}. Hence $|\Exc_m|\le1$.

To obtain the weight bound, let $\wt(P)$ denote the number of nonzero
coefficients of $P\in\F[X]$. For nonzero $P$ of order $k$ at $1$
we claim $\wt(P)\ge 2^{s_2(k)}$. The case $k=0$ is immediate.
Write
\[
        P=E^2+XO^2=(E+O)^2+(1+X)O^2
\]
by separating even and odd exponents. The two summands on the right
have orders of opposite parity whenever both are nonzero.
If $k=2j>0$, then $\nu(E+O)=j$, and
$\wt(P)=\wt(E)+\wt(O)\ge\wt(E+O)$. If $k=2j+1$, then
$\nu(O)=j$ and $\nu(E+O)>j$, whence $\nu(E)=j$ also.
Induction gives the claim since $s_2(2j+1)=s_2(j)+1$.

Distinct primes in $W_m$ give distinct $x_{p,m}$, since the squarefree
part of $2^{m+2}-x_{p,m}^2$ determines $p$. Therefore the weight
is $|\First_m|+|\Exc_m|$. Evaluation at $1$ gives the parity in
\eqref{eq:weight}. For nonsquarefree $m$, $k_m>0$ forces weight
at least two. For squarefree $m$, a correction requires $m=p d_p$.
These observations prove the remaining assertions.
\end{proof}

\subsection{Bounds without a finite computation}
The single possible correction costs little when we count orders.
We state the resulting estimates separately to make explicit how
much follows from the moment calculation alone.

\begin{corollary}\label{cor:elementary}
At most $O(Y/\log^2Y)$ odd integers $m\le Y$ have $\First_m$ empty.
For fixed positive odd $b$ and finite $S$ as in Section~\ref{sec:statements},
\begin{equation}\label{eq:weaker}
 P_{b,S}(X)\ge\frac{\log_2 X}{2b}\prod_{\ell\in S}(1-\ell^{-1})
     -O_{b,S}\!\left(\frac{\log X}{(\log\log X)^2}\right).
\end{equation}
In particular $\Cl(K_p)$ contains a cyclic subgroup of order $b$
for infinitely many $p\in\Primes$. One prime with $b\mid d_p$
satisfies $p<2^{9b+2}$.
\end{corollary}

\begin{proof}
Only $m=p d_p$ need be counted for a possible failure by
Theorem~\ref{thm:moment}. The estimate following~\eqref{eq:shortinv}
bounds their number. Put $Y=\lfloor\log_2 X\rfloor-2$.
The admissible orders $m=bv\le Y$ have $v$ odd and prime to
each $\ell\in S$, including those dividing $b$. Inclusion-exclusion
gives
\begin{equation}\label{eq:mv}
             \frac{Y}{2b}\prod_{\ell\in S}(1-\ell^{-1})+O_S(1)
\end{equation}
such orders. Each nonempty $\First_m$ supplies a different prime up to
$X$. Subtracting the possible failures proves~\eqref{eq:weaker}.
The dyadic class generates a cyclic group containing a subgroup of
order $b$ when $b\mid d_p$. The nonsquarefree index $9b$ supplies
the asserted witness for divisibility.
\end{proof}

\begin{corollary}
For every integer $r\ge2$, let $L=2^r-1$ and $m=L\rad(L)$. Then
\[
                  |\First_m|\ge 2^{r-1}-1\ge\sqrt m/2-1 .
\]
For each fixed positive odd $b$ these orders can be taken divisible
by $b$ for infinitely many $r$.
\end{corollary}
\begin{proof}
Here $\rad(m)=\rad(L)$, so $k_m=2^{r-1}-1$ has $r-1$ set bits.
Use~\eqref{eq:weight}, remove at most one correction and note
$\sqrt m\le L$. For $b>1$ let $r$ run through multiples of the
order of $2$ modulo $b$.
\end{proof}

\subsection{One finite ramified prime}
\begin{corollary}\label{cor:dihedral}
For every odd $b>1$ there are infinitely many linearly disjoint
Galois extensions of $\Q$ with group $C_b\rtimes C_2$, with $C_2$
acting by inversion. Each is ramified at just one finite prime
$p\in\Primes$, with ramification index two. Its degree-$b$ reflection
fixed fields have discriminant $(-p)^{(b-1)/2}$. In particular
\[
                      \mathcal C(X)\ge(1/6-o(1))\log_2 X .
\]
\end{corollary}

\begin{proof}
For $b\mid d_p$ the class group has a cyclic quotient of order $b$.
Indeed, for each prime power exactly dividing $b$, choose a cyclic
primary factor of at least that order and project onto the required
quotient. The image of the dyadic class itself need not generate the
quotient.

By the Hilbert class field theorem, this quotient gives an unramified
cyclic extension $M/K_p$ of degree $b$.
Conjugation acts on ideal classes by inversion and stabilizes the
kernel. Equivariance of the Artin map makes $M/\Q$ Galois.
Complex conjugation splits the sequence with kernel $C_b$ and acts
on it by inversion. At $p$ the ramification index is two by
multiplicativity, hence tame. There is no other finite ramification.
For the class field and discriminant facts used here see~\cite{neukirch}.

Choose one such extension for each of the infinitely many distinct
$p$ from Corollary~\ref{cor:elementary}. Its intersection with any
finite compositum of the others is unramified at every finite prime
of $\Q$, since composita of unramified local extensions stay unramified.
By the Minkowski discriminant bound this intersection is $\Q$.
Galoisness gives the asserted linear disjointness.

On the cosets of a reflection subgroup, identified with $\Z/b\Z$,
a reflection acts by $i\mapsto c-i$. It fixes one letter and exchanges
$(b-1)/2$ pairs. Every involution is a reflection, so the tame
discriminant exponent, the degree minus the number of inertia orbits,
is $(b-1)/2$. The cycle type of complex conjugation gives the same
number of complex pairs and hence the stated sign. For $b=3$, apply
\eqref{eq:weaker} with $S$ empty.
\end{proof}

\section{An invariant coordinate for squarefree orders}\label{sec:coordinate}

For odd squarefree $m$, the combined count in~\eqref{eq:weight}
is odd. It suffices to rule out a singleton when $m>3$. Instead of
transporting every summand to $m$ as in~\eqref{eq:inversion}, we
choose a coordinate that is unchanged by transport.

\subsection{The unit root}
For positive odd $d$ and odd $x$, let $u$ be the unique odd root in
$\Z_2$ of
\[
                         Z^2-xZ+2^d=0.
\]
The two roots modulo two are simple. Define
\[
        R=\frac{u^2-1}{8},\qquad
        \rho_d(x)=\frac{(u^2)^{1/d}-1}{8}\in\Z_2 .
\]
The $d$th power is an automorphism of $1+8\Z_2$, as is seen on its
finite quotients modulo successive powers of two. Changing the sign
of $x$ changes the sign of $u$, so $\rho_d$ is unchanged.
For a solution of~\eqref{eq:norm} at $d$, the two roots at $dv$
are the $v$th powers of the old roots up to a common sign by
\eqref{eq:trace}. Only the power of the odd root is odd. For odd $v$
we therefore have
\begin{equation}\label{eq:invariant}
              \rho_{dv}(x_{p,dv})=\rho_d(x_{p,d}).
\end{equation}

\begin{lemma}\label{lem:isometry}
There is an isometry $\phi_d$ of $\Z_2$ such that
$\phi_d(r(x))=\rho_d(x)$ for every odd $x$.
\end{lemma}
\begin{proof}
Use $x=u+2^d/u$ to obtain
\begin{equation}\label{eq:iso}
   r(x)=R+\frac{2^{d+1}+2^{2d}/(1+8R)}8,\qquad
   R=\frac{(1+8\rho_d(x))^d-1}8 .
\end{equation}
Both right sides of~\eqref{eq:iso} define maps on all of $\Z_2$. At $d=1$ the first
numerator is $4(1+(1+8R)^{-1})$, still divisible by eight.
The difference of the first map at $R_1,R_2$ is $R_1-R_2$ times
\[
                  1-\frac{2^{2d}}{(1+8R_1)(1+8R_2)},
\]
an odd unit. For the second map the multiplier is a geometric sum
of $d$ odd terms, again odd. The maps are bijective modulo every
power of two by injectivity on each finite residue set. Inverting
their composition proves the assertion.
\end{proof}

\subsection{A test for a single summand}
With the notation of~\eqref{eq:bits} define
\[
              A_d(T)=\sum_{p\in\Sel_d}\atom{\rho_d(x_{p,d})}.
\]
This series in $T$ is indexed by the order parameter $d$.
By Lemmas~\ref{lem:binary} and~\ref{lem:isometry} and
Proposition~\ref{prop:moment},
\begin{equation}\label{eq:ordA}
                       \ord_T A_d=(d-1)/2 .
\end{equation}
For odd squarefree $m$ all divisors $u$ in~\eqref{eq:inversion}
correspond to the divisors $d=m/u$ of $m$. The cancellation there
is term by term, so~\eqref{eq:invariant} gives
\begin{equation}\label{eq:invariantSum}
        \sum_{d\mid m} A_d(T)
          =\sum_{p\in\First_m\cup\Exc_m}\atom{\rho_m(x_{p,m})}.
\end{equation}
The coordinate on the right is evaluated on the unfiltered solution,
including for a correction prime.

If the right side has just one term, the left side must equal
$\atom z$ for some $z\in\Z_2$. We will disprove this necessary
condition in two steps. Using the recurrence in Section~\ref{sec:orbit},
we compare degrees $0$ through $24$ in Section~\ref{sec:low}.
We then compare nine consecutive coefficients beginning at a degree
determined by a prime factor of $m$. The second step uses
\begin{equation}\label{eq:atomdiff}
          \ord_T(\atom z+\atom{z'})=2^{v_2(z-z')}\qquad(z\ne z').
\end{equation}
Indeed, the first differing binary digit changes the coefficient at
its own power of two, and all earlier coefficients use only lower digits.

\section{A finite recurrence for the marked coefficients}\label{sec:orbit}

The calculations here and in the next two sections are implemented
in the accompanying standard-library Python file
\texttt{check\_dyadic\_orders.py}. The following specification also gives
the operations needed to reproduce them independently. All coefficients
are binary. We encode a list $(a_0,\ldots,a_{J-1})$ by the integer
$\sum_{j=0}^{J-1}a_j2^j$, writing masks in hexadecimal unless stated
otherwise.

\subsection{Normalizing before truncation}
Work first in $\R$ without truncation. Define
\begin{equation}\label{eq:orbit}
 \begin{aligned}
        (h_0,l_0)&=(B,0),\\
        (h_{s+1},l_{s+1})&=(\od\ev h_s,\ t\od^2(h_s+l_s)).
 \end{aligned}
\end{equation}
Applying~\eqref{eq:trans} twice sends $Hh$ to
$tH\,\od\ev h+t^2\delta\,\od^2 h$ and $\delta l$ to
$t^2\delta\,\od^2l$. Thus
\[
                U^{2s}(HB)=t^s(Hh_s+\delta l_s).
\]
Both $H$ and $\delta$ start at $q$ with coefficient one. Taking
$[q]$ and using~\eqref{eq:marked}, we get the exact identity
\begin{equation}\label{eq:scalar}
 \begin{aligned}
 c_s(t)&=[q^0](h_s+l_s),\\
 t^s c_s(t)&=\sum_{p\in\Sel_{2s+1}}\sum_{j\ge0}
                      P_j(r(x_{p,2s+1}))t^j .
 \end{aligned}
\end{equation}
In particular $c_s(0)=1$. We need the first $K=25$ coefficients
of $c_s$. By Lemma~\ref{lem:split} the two component maps preserve
$t^K\R$, so we may iterate~\eqref{eq:orbit} directly in $\R/t^K\R$.
This avoids any division of truncated series by $t$.

\subsection{Encoding products}
Represent each component by a finite set of triples, adding sets by
symmetric difference. A triple $(j,c,S)$ represents the product
\begin{equation}\label{eq:term}
       t^j Z^c B_{0,0}\prod_{(b,a)\in S} B_{b,a},\qquad Z=t\delta(q),
\end{equation}
where $0\le c\le j<K$ and $S$ consists of distinct pairs with
$1\le b\le4$ and $0\le a\le b+1$. Initially the first set contains
only $(0,0,\varnothing)$ and the second is empty. Two rules suffice
to reduce products. Frobenius gives
$B_{b,a}^2=B_{b+1,a+1}$. Also~\eqref{eq:units} lets us discard
$B_{b,a}^{\pm1}$ as soon as
\begin{equation}\label{eq:drop}
                         j+2^b-1\ge K .
\end{equation}
In particular this drops every $b\ge5$. Only the explicit exponent
$j$ is used in~\eqref{eq:drop}. We keep $Z=t\delta$ intact and
make no assumption that $\delta$ itself lies in $\R$.

Here are the operations for computing $\ev$ and $\od$ on a triple.
The indices of all $B$ factors given in the steps below are those
after replacing $q^2$ by $q$. Powers of $Z$ are counted before that
replacement.

\begin{enumerate}
\item Move $B_{b,a}$ with $a>0$ to $B_{b,a-1}$. For $a=0$ keep
$B_{b,0}$ as a factor and call $b$ active. This includes the implicit
$b=0$ in~\eqref{eq:term}.
\item For every active $b$ multiply independently by one of
\[
          \frac{B_{b+1,1}}{B_{b+1,2}}\qquad\text{or}\qquad
          t^{2^b-1} Z B_{b+1,2}.
\]
These are the two terms of~\eqref{eq:active} after rescaling its
even factors. The prefactor $B_{b,1}$ there accounts for the retained
$B_{b,0}$.
\item Let $r$ be $c$ plus the number of second choices.
Send the term to $\ev$ for even $r$ and to $\od$ for odd $r$.
Add the sum of $2^b-1$ over second choices and $\lfloor r/2\rfloor$
to $j$, and put $c=\lfloor r/2\rfloor$. This is the reduction
$Z^2=tZ(t,q^2)$ after extracting a possible single $Z$.
Discard $j\ge K$.
\item Collect exponents at each $(b,a)$. In increasing $b$, write
each signed exponent as $2e+\eta$ with $\eta\in\{0,1\}$, keep
$\eta$ and carry $e$ to $(b+1,a+1)$. Apply~\eqref{eq:drop} and
toggle the resulting triple in the indicated output set.
\end{enumerate}

The shifts and carries preserve $0\le a\le b+1$, and $B_{0,0}$
persists once. For multiplication by $t$ in~\eqref{eq:orbit},
increase $j$ by one and delete terms reaching $K$, leaving any
newly redundant factors until the next split. To read $c_s$ toggle
bit $j$ for every triple of either set with $c=0$, since $Z$ has
zero constant term in $q$ and every $B_{b,a}$ has constant term one.

The checker stores $S$ by six integers indexed by $i=1+b-a$,
$0\le i\le5$. Each occurrence of $(b,a)$ adds $2^b$ to integer $i$.
A carry remains in the same integer. At the new degree $j$,
reduction modulo the smallest power of two strictly greater than
$K-j$ retains exactly the bits $2^b\le K-j$. This implements
step~4 even for negative entries. The retained bits recover $S$.

\begin{calculation}[Full states]\label{calc:states}
After $76$ transitions the two sets are identical to the corresponding
sets after $12$ transitions. Their respective sizes are $74$ and $83$.
For $0\le s\le76$ the maximum size of each component is $87$.
\end{calculation}

The function \texttt{orbit} compares both sets of triples, checks
the $77$ scalar masks through step $76$ and compares the pairs
at $s$ and $s+64$ for $12\le s\le72$ using an iteration through $136$.
The transition is deterministic. The full equality in
Calculation~\ref{calc:states} therefore gives
\begin{equation}\label{eq:period}
          c_{s+64}(t)\equiv c_s(t)\pmod{t^{25}}\qquad(s\ge12).
\end{equation}
This inference requires neither linear independence of the products
in~\eqref{eq:term} nor a recurrence guessed from the scalar values.

\section{Comparison through degree twenty-four}\label{sec:low}

\subsection{Changing the basis in finite precision}
For each $d$ we need to convert sums of the $P_j$ to sums of
$b_j\circ\phi_d$. Fix a width $J$. Both lists for $0\le j<J$
are bases of the span of $b_0,\ldots,b_{J-1}$ by
Lemma~\ref{lem:binary}. To compute the conversion, take the matrices
\begin{equation}\label{eq:rows}
 M_{nj}=P_j(T_n),\qquad
 N_{nj}=b_j(\rho_d(2n+1)),\qquad 0\le n,j<J .
\end{equation}
The first matrix is lower triangular with diagonal one, since
$P_j(T_n)=\binom{n+j}{2j}\bmod2$. Thus $M^{-1}N$ converts
a row of summed moments for \emph{any} finite population. Indeed
the coordinates of each target function in the first basis are
determined by these evaluations. Equivalently, express an input
row as a sum of rows of $M$ from the last column down and sum the
corresponding rows of $N$. The checker reduces $(M\mid N)$ by
binary row operations, using the recurrence for $J_n$ to form $M$.

Take $J=25$. For $0\le s\le24$ use the coefficients of
$t^s c_s(t)\bmod t^{25}$ as input for $d=2s+1$. Only $\rho_d(x)$
modulo $32$ is needed by~\eqref{eq:bits}. Lift the odd root of
$u^2-xu+2^d=0$ one bit at a time to modulus $256$. The derivative
is odd, so each bit is forced. The unique $0\le r<32$ with
\[
                         (1+8r)^d\equiv u^2\pmod{256}
\]
gives the desired residue. The checker inverts this power map by
tabulating its $32$ values. By~\eqref{eq:ordA} all $d>49$ contribute
zero through degree $24$.

\subsection{The subset test}
\begin{calculation}[Small divisors]\label{calc:low}
The masks of $A_d\bmod T^{25}$, in order of increasing odd $d$
from $1$ through $49$, read by rows, are
\begin{center}
\begin{tabular}{@{}l@{\qquad}l@{}}
 $d$ & \multicolumn{1}{l}{Masks}\\
 \hline
 $1,3,\ldots,9$   & \texttt{0000f0f 0050f0a 101f1a4 11e2728 00797d0}\\
 $11,13,\ldots,19$ & \texttt{008a3a0 18de640 18c7280 0a9ad00 0a53a00}\\
 $21,23,\ldots,29$ & \texttt{1ec2400 1fb2800 127d000 1a3a000 1a64000}\\
 $31,33,\ldots,39$ & \texttt{0728000 0ad0000 13a0000 0240000 1280000}\\
 $41,43,\ldots,49$ & \texttt{1d00000 1a00000 0400000 0800000 1000000}
\end{tabular}
\end{center}
For each subset of the $14$ odd primes up to $47$, let $n$ be its
product. The only products satisfying
\[
           \sum_{d\mid n}A_d(T)\equiv\atom r\pmod{T^{25}}
                   \quad\text{for some }0\le r<32
\]
are $n=1$ and $n=3$.
\end{calculation}

For the last test, add the masks with $d\mid n$ by exclusive-or
and compare with the $32$ distinct masks of $(1+T)^r\bmod T^{25}$.
The function \texttt{low\_test} checks all $16\,384$ products both
by direct divisibility and by summing over subsets. These masks,
like those in the next section, are computed from the recurrence.
The displayed values serve as comparisons.

If $m$ is odd and squarefree, its divisors through $49$ depend
only on its prime factors through $47$. Thus a single summand
in~\eqref{eq:invariantSum} excludes every prime factor of $m$ from
$5$ through $47$. Larger prime factors still need to be considered.

\section{A uniform comparison at the next divisor}\label{sec:high}

\subsection{Locating the first difference}
Assume that $m>3$ is odd and squarefree and that the left side
of~\eqref{eq:invariantSum} is $\atom z$. Let $L$ be the least
prime divisor of $m$ exceeding three and put $a=(L-1)/2$.
The divisors below $L$ contribute $\atom{z_0}$, where
\begin{equation}\label{eq:base}
 z_0=
 \begin{cases}
       \rho_1(1), & 3\nmid m,\\
       \rho_3(1), & 3\mid m .
 \end{cases}
\end{equation}
Indeed the only term at $1$ comes from $7$. At $3$ the two terms
come from $7,31$, and the one from $7$ cancels that at $1$
by~\eqref{eq:invariant}.

Among the remaining divisors, $d=L$ alone has lowest order $a$
by~\eqref{eq:ordA}. Hence $\ord_T(\atom z+\atom{z_0})=a$, forcing
$a$ to be a power of two by~\eqref{eq:atomdiff}. Write $L=2^h+1$.
Any odd divisor $v>1$ of $h$ would factor $L$ by applying
$X+1\mid X^v+1$ at $X=2^{h/v}$. Thus $h$ is a power of two.
Calculation~\ref{calc:low} excludes $5$ and $17$, so
\begin{equation}\label{eq:large}
                L\ge257,\qquad a\ge128,\qquad 64\mid a .
\end{equation}

The digits of $z,z_0$ of value less than $a$ agree and their
digits of value $a$ differ. By~\eqref{eq:bits} the coefficients of
$\atom z+\atom{z_0}$ in degrees $a,\ldots,a+8$ are exactly the
coefficients of $\atom{z_0}$ in degrees $0,\ldots,8$. Only divisors
\[
                 d=L+2e,\qquad 0\le e\le8,
\]
can affect this comparison among the remaining terms, whether
prime or composite. We next reduce the computation at these large
degrees to nine moments of bounded index.

\subsection{A difference on the space of moments}
Write $\mathcal B_j$ for the span over $\F$ of $b_0,\ldots,b_j$
as functions on $\Z_2$. They are independent by evaluation at
$0,\ldots,j$. For a power of two $a\ge128$, put
\[
                     \Delta_a f(w)=f(w+a)+f(w).
\]
Every function in $\mathcal B_{a+8}$ depends only on $w\bmod 2a$.
Translation by $a$ toggles the digit of value $a$ and fixes all lower
digits. Thus $\Delta_a$ kills $\mathcal B_{a-1}$ and sends
$b_{a+k}$ to $b_k$ for $0\le k\le8$. In particular it induces an
isomorphism
\begin{equation}\label{eq:quotient}
               \mathcal B_{a+8}/\mathcal B_{a-1}
                       \longrightarrow\mathcal B_8 .
\end{equation}

\begin{lemma}\label{lem:delta}
For $0\le k\le8$ and positive odd $d$ the map in~\eqref{eq:quotient}
satisfies
\[
       \Delta_a P_{a+k}=P_k,\qquad
       \Delta_a(b_{a+k}\circ\phi_d)=b_k\circ\phi_d .
\]
\end{lemma}
\begin{proof}
As $T_{n+2a}-T_n=2an+2a^2+a$, we may evaluate the first
difference on $w=T_n$ using $T_{n+2a}$. In $\F$ this gives
\[
 \begin{aligned}
 \Delta_a P_{a+k}(T_n)
   &=[v^{2a+2k}](1+v)^{n+a+k}\big((1+v)^{2a}+1\big)\\
   &=[v^{2k}](1+v)^{n+k}(1+v^a)
     =\binom{n+k}{2k}\bmod2 .
 \end{aligned}
\]
Here $2k\le16<a$. Density of the triangular numbers proves the
identity on $\Z_2$. For the second, the isometry gives
$\phi_d(w+a)\equiv\phi_d(w)+a\pmod{2a}$. Apply the same digit rule
to this output.
\end{proof}

At $d=L+2e$, the sum over the population $\Sel_d$ defines a linear
functional on $\mathcal B_{a+8}$ by evaluation at the $r(x_{p,d})$.
It annihilates $\mathcal B_{a-1}$ by~\eqref{eq:ordA}, since
$(d-1)/2=a+e$ and the $b_j\circ\phi_d$ with $j<a$ form a basis
of that subspace. The functional therefore descends to the quotient
in~\eqref{eq:quotient}. Lemma~\ref{lem:delta} shows that the
conversion between the two lists in degrees $a,\ldots,a+8$ is
precisely~\eqref{eq:rows} at width nine. No lower coefficient is
needed.

\subsection{The nine columns}
By~\eqref{eq:scalar}, the shifted input list has mask given by
\begin{equation}\label{eq:shift}
            t^e c_{a+e}(t)\equiv t^e c_{64+e}(t)\pmod{t^9}.
\end{equation}
Indeed both indices lie in the range of~\eqref{eq:period}, and
\eqref{eq:large} makes their difference a multiple of $64$. To form the output matrix
we need only $\rho_d(x)\bmod16$. Since $d\ge257$ we have
$u\equiv x\pmod{128}$, and $d=2a+1+2e\equiv1+2e\pmod{128}$.
Thus the desired residue is the unique $0\le r<16$ with
\begin{equation}\label{eq:highroot}
                      (1+8r)^{1+2e}\equiv x^2\pmod{128}.
\end{equation}
Only the exponent is reduced. The root used here is that for the
large $d$, which is why $x^2$ occurs on the right.
Equations~\eqref{eq:shift} and~\eqref{eq:highroot} remove all
dependence on $L$.

\begin{calculation}[Nine coefficients]\label{calc:high}
For $d=L+2e$, the masks of the nine coefficients of $A_d$ starting
at degree $a$ are as follows.
\[
\begin{array}{c|ccccccccc}
 e &0&1&2&3&4&5&6&7&8\\ \hline
 \text{mask}&
 \mathtt{0ad}&\mathtt{13a}&\mathtt{024}&\mathtt{128}&\mathtt{1d0}&
 \mathtt{1a0}&\mathtt{040}&\mathtt{080}&\mathtt{100}
\end{array}
\]
The target $\atom{z_0}\bmod T^9$ from~\eqref{eq:base} and the
unique subsets of columns summing to it are
\[
 \begin{array}{c|c|c|l}
 & z_0\bmod16 & \text{target} & \{e:L+2e\mid m\}\\ \hline
 3\nmid m &11&\mathtt{10f}&\{0,1,3,4,5,6,7,8\}\\
 3\mid m  & 2&\mathtt{005}&\{0,3,7,8\}.
 \end{array}
\]
\end{calculation}

Each column has lowest set bit $e$, proving invertibility and
permitting elimination in increasing order. The function
\texttt{high\_test} computes all nine columns, checks all $512$
column subsets and recovers the two subset masks $507$ and $393$
in decimal. At $L=257$ it also compares the nine-dimensional
computation with the full $137$-row change of basis and checks
the differences over the $512$ positions of a period of
$T_n\bmod256$. Uniformity for unbounded $L$ follows from the
difference argument above.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:all}]
Both solutions in Calculation~\ref{calc:high} force $L+16\mid m$.
Since $h$ is even, $L=2^h+1\equiv2\pmod3$, so $3\mid L+16$.
This is impossible if $3\nmid m$. Otherwise $(L+16)/3$ divides $m/3$
and lies strictly between $1$ and $L$. By squarefreeness and the
choice of $L$, every prime factor of $m/3$ is at least $L$, again
a contradiction.

Thus~\eqref{eq:invariantSum} cannot be a single summand for
squarefree $m>3$. The combined count is odd, so it is at least
three. Removing at most one correction gives at least two selected
first primes. The cases $m=1,3$ have the respective witnesses $7,31$.
Theorem~\ref{thm:moment} gives every odd nonsquarefree order, and
\eqref{eq:norm} supplies the asserted bound on $p$.
\end{proof}

\newpage
\section{Counting primes and cubic discriminants}\label{sec:counts}

\begin{corollary}\label{cor:counts}
For every fixed positive odd $b$ and finite set $S$ of odd primes,
both bounds in~\eqref{eq:counts} hold. In addition there is a
prime $p\in\Primes$ with $d_p=b$ and $p<2^{b+2}$.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:all} at $m=b$ gives the exact order.
Put $Y=\lfloor\log_2 X\rfloor-2$. Discard $1,3$ and all
$m=d_p p^a\le Y$ with $a\ge1$. For $a=1$ this costs
$O(Y/\log^2 Y)$ by Section~\ref{sec:short}. For $a\ge2$ at most
$\sqrt Y\log_2 Y$ pairs $p,a$ occur, within the same error.

By~\eqref{eq:weight} and Theorem~\ref{thm:all}, each remaining odd
index gives at least two selected first primes up to $X$, and each
squarefree one gives at least three. Distinct orders give disjoint
sets. Doubling~\eqref{eq:mv} and allowing for discarded indices
proves the bound for $P_{b,S}(X)$.

For $b=3$ and $S$ empty there are $Y/6+O(1)$ odd multiples of three.
The remaining squarefree multiples supply $(1/\pi^2+o(1))Y$ extra
primes, since their density from~\eqref{eq:sieve} is
\[
     \frac13\left(1-\frac12\right)\left(1-\frac13\right)
          \prod_{\ell\ge5\ {\rm prime}}(1-\ell^{-2})
     =\frac1{\pi^2}
\]
by $\zeta(2)=\pi^2/6$. Each of the resulting $(1/3+1/\pi^2-o(1))Y$ primes
gives a distinct cubic discriminant $-p$ by Section~\ref{sec:short}.
\end{proof}

\subsection*{Use of generative AI}
The author used generative AI for mathematical exploration, proof checking and writing, and takes responsibility for this paper.

\end{document}